\documentclass[11pt,twoside,a4paper]{article}
\usepackage[textwidth=155mm,textheight=232mm,top=31mm,hcentering,
            headheight=14pt,headsep=17pt,footskip=26pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{lmodern}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{fancyhdr}
\usepackage[unicode,hidelinks,pdfdisplaydoctitle,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Strong Atiyah permanence for graphs of groups with commensurated co-amenable edge images},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Rational von Neumann ranks for graphs of groups and preimages of clique subgroups},
  pdfkeywords={strong Atiyah conjecture, von Neumann dimension, graphs of groups, co-amenability, graph products}
}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\tr}{tr}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathcal{N}}
\newcommand{\U}{\mathcal{U}}
\newcommand{\eps}{\varepsilon}
\newcommand{\rk}{r}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{\vspace{-2.1em}\LARGE Strong Atiyah permanence for graphs of groups\\[2pt]
with commensurated co-amenable edge images}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 28, 2026}

\begin{document}
\maketitle
\begin{abstract}
Let \(G\) be the fundamental group of a connected graph of groups.
Suppose each edge image is commensurated and co-amenable in its
incident vertex group. If the additive groups generated by rational
von Neumann ranks at the vertices are discrete, then the rank group
of \(G\) is their algebraic sum. Both inclusions of an edge group
may have infinite index, and the vertex denominators may be unbounded.
The proof uses finite unions of double cosets to transport an
optimization over rational subspaces. The same optimization is
preserved by the new vertex inclusions after amalgamation. This
allows us to reduce rank bounds for a homomorphism into a graph
product of amenable groups to bounds on preimages of conjugates of
clique subgroups.
\end{abstract}

\section{Introduction}\label{sec:intro}

For a discrete group \(G\) and a finite rectangular matrix \(D\) over
\(\Q G\), let \(\rk_G(D)\) be the von Neumann dimension of the closure
of the image of \(D\) acting by left convolution. We use the sum of
the diagonal traces, so that \(\rk_G(I_n)=n\). Put
\[
 \Lambda(G)=\big\langle \rk_G(D):D\text{ over }\Q G\big\rangle_{\Z},
 \qquad
 d_G=\lcm\{\,|F|: F\le G,\ |F|<\infty\,\},
\]
where \(d_G=\infty\) if no finite common multiple exists.
For finite \(d_G\), the rational strong Atiyah conjecture asks for
\(\Lambda(G)=d_G^{-1}\Z\) \cite{Atiyah,Luck}. The average of a finite
subgroup \(F\) has rank \(1/|F|\), so only the upper inclusion needs
proof. Equivalently, the kernel dimension of every integral group-ring
matrix belongs to \(d_G^{-1}\Z\), by rank-nullity and clearing
denominators.

A subgroup \(H\le V\) is \emph{commensurated} if \(H\) and
\(gHg^{-1}\) are commensurable for every \(g\in V\), meaning that
their intersection has finite index in both. Equivalently, the
\(H\)-orbits in \(V/H\) are finite. The subgroup is \emph{co-amenable}
if \(V/H\) admits a left \(V\)-invariant mean. All edge maps below
are injective.

\begin{mainthm}\label{thm:graph}
Let \(G\) be the fundamental group of a connected graph of groups
with vertex groups \(G_v\). Suppose each edge image is commensurated
and co-amenable in the vertex group at its end. If every
\(\Lambda(G_v)\) is discrete, then
\[
                         \Lambda(G)=\sum_v\Lambda(G_v).
\]
The sum consists of finite sums, even for an infinite graph.
\end{mainthm}

A finite subgroup fixes a vertex of the Bass--Serre tree
\cite{Serre}. Indeed, the convex hull of a finite orbit is a
finite invariant subtree, and the action has no inversions at its
center. Thus \(d_G=\lcm_v d_{G_v}\). In particular, when \(d_G\) is
finite, the rational strong Atiyah conjecture passes from the vertex
groups to \(G\). The same argument applies to an action without
inversions on a tree by taking the quotient graph of groups.

\subsection*{Preimages of clique subgroups}
Let \(P\) be the graph product of groups \(P_v\) over a simplicial
graph \(\Gamma\). This is the free product with the relations that
adjacent factors commute. For a set \(S\) of vertices write \(P_S\)
for the full subgroup generated by those factors. Deleting the
other factors defines a retraction onto \(P_S\). Given a homomorphism
\(\phi:G\to P\), write
\[
                    G(g,S)=\phi^{-1}(gP_Sg^{-1})\qquad(g\in P).
\]
We include the empty clique, whose preimage is \(\ker\phi\).

\begin{mainthm}\label{thm:clique}
Suppose the groups \(P_v\) are amenable. Let \(d\) be a positive
integer. If \(\Lambda(G(g,C))\subseteq d^{-1}\Z\) for every \(g\in P\)
and every finite clique \(C\), then \(\Lambda(G)\subseteq d^{-1}\Z\).
\end{mainthm}

The conjugating elements run through the entire target, even when
\(\phi\) has proper image. When \(d_G<\infty\), one can take \(d=d_G\)
if the indicated preimages satisfy the rational strong Atiyah
conjecture. For a right-angled Artin target it suffices to check the
kernel alone (Corollary~\ref{cor:raag}).

\subsection*{Related work}
Mghirbi and Douglas \cite[Theorem~A]{MD} prove the rank-group formula
when each edge has finite index at both ends. Their edge minimum
\cite[Theorem~2.1]{MD} and their comparison of maximizing subspaces
\cite[\S\S 3--5]{MD} are the starting points of our proof. We give the
arguments needed here, including the case of an analytic projection
on the input of a matrix. Finite \emph{order} of the edge group is a
different hypothesis. For countable fundamental groups with bounded
torsion, S\'anchez-Peralta \cite[Theorem~1.1]{SP} proves permanence
over a conjugation-stable subfield of \(\C\) for finite edge groups.
Even the trivial subgroup of a nonamenable vertex group fails
co-amenability.

Section~\ref{sec:lattices} gives an infinite-index example with
edge group \(\Z^2\). Neither vertex normalizes any finite-index
subgroup of the edge lattice. The two vertex rank groups
\(\frac12\Z\) and \(\frac13\Z\) generate \(\frac16\Z\) in the amalgam.

For right-angled Artin and Coxeter groups and related extensions, see
Linnell, Okun and Schick \cite{LOS}. Our contemporaneous companion paper
\cite{WP} treats tree actions of countable
groups by an incidence operator and proves the commensurated
subgroup and clique results for complex rank bounds. The proofs
below use only bounds over the rational group rings and are
independent of \cite{WP}. We therefore define
our competitors by systems of equations over \(\Q\) and carry
out the comparison over that field. The rank-group formula in
Theorem~\ref{thm:graph} also allows a nondiscrete sum.

\subsection*{The problem of iteration}
For a product of two vertex matrices over an amalgam, one minimizes
the sum of two ranks using a single projection at the edge. Even for
\(X=Y=1\), the two terms \(\rk(w)\) and \(\rk(1-w)\) have separate
minima zero while their sum is always one. To use the vertex rank
bounds we must replace the range of \(w\) by rational subspaces in
a way that controls both terms together.

A second difficulty arises at the next edge. Its image may be
co-amenable in the original vertex group without being co-amenable
in the amalgam. We therefore ask whether induction preserves
the greatest maximizing subspace for each value of a real
parameter. We test this property by an integrated rank
inequality in Section~\ref{sec:transport}. Finite unions of double
cosets prove the inequality under our local hypotheses in
Section~\ref{sec:windows}. The same inequality for the new vertex
inclusions follows from the edge minimum in
Section~\ref{sec:amalgam}. This supplies the induction used in
Sections~\ref{sec:graph} and~\ref{sec:clique}.

\section{Rational subspaces and their maximizers}\label{sec:round}

Write \(\N_V\) for the group von Neumann algebra of \(V\) and
\(\U_V\) for its ring of affiliated operators. Matrices multiply
columns on the left, so our modules are right modules. A projection
\(s\in M_m(\N_V)\) gives both a closed subspace of \(\ell^2(V)^m\)
and a module \(s\U_V^m\). We use the same letter \(S\) for these
two realizations. Its dimension is
\(\dim_V S=\sum_i\langle s_{ii}\delta_1,\delta_1\rangle\).
We omit the subscript when the group is fixed.

We recall the facts about these realizations that we use
\cite[Chapters~1 and~8]{Luck}. An affiliated matrix has a generalized
inverse obtained by inverting on its support and extending by zero.
Thus its algebraic image over \(\U_V\) is the module of its range
projection. Polar decomposition gives rank-nullity. Sums and
intersections are again projection modules, by taking a row map for
the sum and a kernel for the intersection. In particular,
\begin{equation}\label{eq:modular}
 \dim(L+M)+\dim(L\cap M)=\dim L+\dim M.
\end{equation}
In Hilbert space, images and sums in this convention are closed
after the operation. Faithfulness of the trace makes dimension
strictly increasing under proper inclusion.

For \(H\le V\), the decomposition of \(\ell^2(V)\) over the right
translates \(Hg\) gives a trace-preserving inclusion
\(\N_H\hookrightarrow\N_V\). It extends to affiliated rings and
preserves generalized inverses. The induced module of \(S=s\U_H^m\)
is \(S^V=s\U_V^m\). Induction preserves dimension, kernels, images,
sums and intersections, since all the projections computing these
operations extend by the same formulas. In particular,
\begin{equation}\label{eq:subgroup}
              \rk_V(D)=\rk_H(D)\qquad(D\text{ over }\U_H).
\end{equation}

\subsection{Linear systems}
We call a subspace of \(\U_V^m\) \emph{rational} if it has a
description
\begin{equation}\label{eq:system}
       L=\{x\in\U_V^m:\ \exists y\in\U_V^k,\ Ax+By=0\}
       \qquad(A,B\text{ over }\Q V).
\end{equation}
The auxiliary variables allow images as well as kernels. Combining
systems proves closure under sums, intersections, direct sums, and
images and inverse images by rational group-ring matrices.
Projection of the solution module onto \(x\) has kernel isomorphic
to \(\ker B\). Hence
\begin{equation}\label{eq:dimension}
                 \dim L=m-\rk_V([A\ B])+\rk_V(B).
\end{equation}
The same system over any overgroup defines the induced subspace.

For a positive integer \(d\), we say that \(V\) has a \emph{rank bound with denominator \(d\)} if
\(\Lambda(V)\subseteq d^{-1}\Z\). Such a bound gives the same bound
on the dimensions in \eqref{eq:dimension}, including over subgroups
by \eqref{eq:subgroup}. We use it without assuming that \(d\) is
minimal. Conversely, a discrete \(\Lambda(V)\) has the form
\(d^{-1}\Z\) for some positive integer \(d\), since it contains \(1\).

\subsection{The greatest maximizer}
Suppose \(\Lambda(V)\) is discrete. For any projection module
\(S\le\U_V^m\) and \(0<t<1\), consider
\[
       f_{S,t}(L)=\dim(S\cap L)-t\dim L,\qquad
       F_S(t)=\sup_{L\ \mathrm{rational}} f_{S,t}(L).
\]
The dimensions of the competitors \(L\) take only finitely many
values. This need not hold for \(\dim(S\cap L)\).

\begin{lemma}\label{lem:envelope}
There is a greatest rational maximizer \(P_t^V(S)\) under inclusion.
It is constant on each open interval of a finite subdivision of
\((0,1)\). For \(0\le u\le1\),
\begin{equation}\label{eq:integral}
 F_S(u)=\int_u^1\dim P_t^V(S)\,dt,\qquad
 \int_0^1\dim P_t^V(S)\,dt=\dim S,
\end{equation}
where the same supremum defines \(F_S\) at the endpoints.
For \(0<u<1\), \(\dim P_u^V(S)=-F'_{S,-}(u)\).
\end{lemma}
\begin{proof}
Fix \(t\) and write \(e(L)=F_S(t)-f_{S,t}(L)\). The inclusion
\((S\cap L)+(S\cap M)\subseteq S\cap(L+M)\) and
\eqref{eq:modular} give
\[
               e(L+M)+e(L\cap M)\le e(L)+e(M).
\]
For each positive integer \(j\), take the largest dimension \(b_j\)
of a rational \(L\) with \(e(L)<1/j\). The sequence \(b_j\) is
nonincreasing with finite range. Fix \(j\) after stabilization
and choose such an \(L\) of dimension \(b_j\). If
\(e(M)<1/j-e(L)\), then \(e(L+M)<1/j\), so \(M\subseteq L\).
There are such \(M\) of dimension \(b_j\) with arbitrarily small
deficit. All equal \(L\), whence \(e(L)=0\). The same containment
applies to every maximizer.

Taking the supremal intercept separately for each possible slope
exhibits \(F_S\) as the maximum of finitely many affine functions.
Any maximizing line at an interior point of a linearity interval
agrees with \(F_S\) on the entire interval. The set of maximizers,
and hence its greatest member, is constant there. At a breakpoint
the line from the left still attains the value and has the largest
maximizing dimension. This proves the derivative formula, including
ties. Integration gives \eqref{eq:integral}, since \(F_S(1)=0\)
and \(F_S(0)=\dim S\) by the zero and full competitors.
\end{proof}

\begin{lemma}[Comparison]\label{lem:comparison}
Let \(D\) be a matrix over \(\Q V\). If \(DS\subseteq T\), then
\[
                        DP_t^V(S)\subseteq P_t^V(T).
\]
The operation \(P_t^V\) commutes with finite direct sums and fixes
every rational subspace.
\end{lemma}
\begin{proof}
Put \(L=P_t^V(S)\), \(M=P_t^V(T)\),
\(L'=L\cap D^{-1}M\) and \(M'=M+DL\). The map \(D\) induces an
isomorphism \(L/L'\to M'/M\) and an injection
\[
                (L\cap S)/(L'\cap S)\longrightarrow
                (M'\cap T)/(M\cap T).
\]
The two dimension differences for the isomorphism agree, while
the intersection differences are ordered by the injection. Thus
\[
 0\le f_{S,t}(L)-f_{S,t}(L')
   \le f_{T,t}(M')-f_{T,t}(M)\le0 .
\]
Greatestness gives \(M'=M\). Apply comparison to the inclusions
and projections of summands to get the direct sum assertion.
If \(S\) is rational, the bound
\(\dim(S\cap L)\le\min\{\dim S,\dim L\}\) shows that \(S\) is
the unique maximizer.
\end{proof}

For later use, comparison with \(T=DS\) gives
\begin{equation}\label{eq:image}
              \int_0^1\dim DP_t^V(S)\,dt\le\dim DS.
\end{equation}
The parameter must be shared across summands. In particular,
comparison for the two inclusions of \(S\cap T\) gives
\[
       \int_0^1\dim\bigl(P_t^V(S)\cap P_t^V(T)\bigr)\,dt
          \ge \dim(S\cap T).
\]
Group isomorphisms preserve the trace and transport the defining
systems, so they also transport the greatest maximizers.

\section{When induction preserves maximizers}\label{sec:transport}

\begin{definition}\label{def:preserve}
Suppose \(\Lambda(V)\) is discrete and \(H\le V\).
We say that \(H\le V\) \emph{preserves rounding} if
\[
                P_t^V(S^V)=(P_t^H(S))^V
\]
for every \(S\le\U_H^m\), every \(m\) and every \(0<t<1\).
\end{definition}

The issue is that new rational competitors become available over
\(V\). The following criterion detects them using only ranks of
matrices with prescribed input projections.

\begin{proposition}\label{prop:test}
Let \(s,p_t\in M_m(\N_H)\) project onto \(S,P_t^H(S)\), respectively.
For discrete \(\Lambda(V)\), the inclusion \(H\le V\) preserves rounding
if and only if, for every such \(S\), every \(k\ge0\) and every
matrix \(D\) over \(\Q V\) with \(m+k\) columns,
\begin{equation}\label{eq:test}
 \int_0^1 \rk_V\bigl(D\diag(p_t,I_k)\bigr)\,dt
           \le \rk_V\bigl(D\diag(s,I_k)\bigr).
\end{equation}
\end{proposition}
\begin{proof}
Necessity follows from \eqref{eq:image} in \(V\) applied to
\(S^V\oplus\U_V^k\) and Lemma~\ref{lem:comparison}.

For sufficiency take any rational competitor \(L\) over \(V\) in
the form \eqref{eq:system}. Use \(D=[A\ B]\). For a projection
\(q\in M_m(\N_V)\) with image \(R\), the map induced by \(A\)
from \(R\) to the quotient by \(\im B\) has kernel \(R\cap L\).
Consequently
\[
              \rk_V([Aq\ B])=\rk_V(B)+\dim R-\dim(R\cap L).
\]
Insert this formula in \eqref{eq:test}. The \(\rk_V(B)\) terms
cancel, as do the input dimensions by \eqref{eq:integral}. Writing
\(R_t=(P_t^H(S))^V\), we find
\[
                \dim(L\cap S^V)\le\int_0^1\dim(L\cap R_t)\,dt .
\]
For any fixed \(0<u<1\), bound the integrand by \(\dim L\) up to
\(u\) and by \(\dim R_t\) thereafter. This gives
\[
              f_{S^V,u}(L)\le\int_u^1\dim R_t\,dt=F_S(u).
\]
Inducing the maximizer from \(H\) realizes equality. Hence the two
envelopes agree. Their left derivatives agree even at breakpoints,
so by Lemma~\ref{lem:envelope} the induced maximizer and the
greatest maximizer over \(V\) have equal dimension. The former is
contained in the latter, proving the claim.
\end{proof}

Preservation is transitive by definition. If \(H\le W\le V\) and
\(H\le V\) preserves rounding, then \(H\le W\) does too, by
\eqref{eq:subgroup} applied to \eqref{eq:test}. Similarly, let
\(V\) be a directed union of groups containing \(H\), all with a
common rank bound. If the inclusion of \(H\) into every stage
preserves rounding, the same holds for \(H\le V\). Indeed the
coefficients of any one \(D\) are supported in a single stage.
This also proves the rank bound for the union.

\subsection{Restriction and induction at finite index}

We need both directions of change of group. They will be applied
to two different subgroups associated to a double coset.

\begin{lemma}\label{lem:finite}
Let \(J\le H\) have index \(h<\infty\), and suppose \(\Lambda(H)\)
is discrete. In coset coordinates, restriction satisfies
\[
                    \Res_J P_t^H(S)=P_t^J(\Res_J S).
\]
Also \(J\le H\) preserves rounding.
\end{lemma}
\begin{proof}
Choose representatives \(g_1=1,\ldots,g_h\) of \(H/J\). The
decomposition into \(g_iJ\) realizes \(\N_H\) in \(M_h(\N_J)\).
Each diagonal block of a represented operator has the same
\(J\)-trace, since the diagonal coefficients at the vectors
\(\delta_{g_i}\) agree. Restriction thus multiplies dimension by
\(h\). The representation extends to affiliated matrices and gives
\begin{equation}\label{eq:coordinates}
                    \U_H=\bigoplus_{i=1}^h g_i\U_J
                    \quad\text{as right \(\U_J\)-modules}.
\end{equation}
Indeed, the represented matrix of \(\sum_i g_i a_i\) has first
column \((a_i)\) for any \(a_i\in\U_J\). If an affiliated matrix
representing an element of \(\U_H\) has zero first column, its
initial support projection annihilates the first coordinate.
All diagonal traces of that projection are then zero, so the
element vanishes. Expanding the coefficients in
\eqref{eq:coordinates} takes rational systems to rational systems.

Assume first \(J\triangleleft H\). Right multiplication by \(g\in H\)
in the restricted coordinates permutes components, conjugates
coefficients by \(g^{-1}\), and multiplies components on the left
by elements of \(J\). These operations preserve rationality,
dimension and inclusion, and their composite preserves \(\Res_J S\).
Thus \(L=P_t^J(\Res_J S)\) is stable under right multiplication by
\(H\). By \eqref{eq:coordinates} it is a right \(\U_H\)-module.

This module is rational over \(H\). In fact, extend its defining
\(J\)-system to \(H\) and apply the rational row map
\((x_i)\mapsto\sum_i g_i x_i\) componentwise. The result is the
\(\U_H\)-span of \(L\) in the original coordinates, which equals
\(L\) by stability. The optimal values over \(J\) and \(H\) therefore
differ by the factor \(h\), and the greatest maximizers correspond.
For arbitrary \(J\), take the finite-index normal core
\(C=\bigcap_{g\in H}gJg^{-1}\). Apply the normal case to \(C\le H\)
and \(C\le J\). Restricting in stages changes coordinates only by
a permutation and multiplication by group elements. Comparison
applied to that change and its inverse identifies the maximizers,
and restriction to \(C\) detects equality.

Finally take \(S\) over \(J\) and restrict \(S^H\) back to \(J\).
The identity coset is a reducing summand for the inducing
projection, since both \(J\) and its complement are left
\(J\)-invariant. Its component is exactly \(S\). By the restriction
formula and direct sums, the identity component of
\(P_t^H(S^H)\) is \(P_t^J(S)\), also as a summand. Taking the
\(\U_H\)-span gives \((P_t^J(S))^H\subseteq P_t^H(S^H)\).

For the reverse inclusion use the expansion \(\sum_g a_g g\)
over representatives of \(J\backslash H\), obtained by taking
adjoints in \eqref{eq:coordinates}. The identity coefficient in
either expansion is the first diagonal block, since the block for
\(a_g g\) vanishes if \(g\notin J\). For a vector of \(P_t^H(S^H)\),
right multiplication by \(g^{-1}\) therefore extracts \(a_g\) in
the identity component. Each \(a_g\) belongs to \(P_t^J(S)\), as
required.
\end{proof}

\section{Commensurated co-amenable inclusions}\label{sec:windows}

\begin{theorem}\label{thm:transport}
If \(\Lambda(V)\) is discrete and \(H\le V\) is commensurated and
co-amenable, then \(H\le V\) preserves rounding.
\end{theorem}

We prove \eqref{eq:test} on finite subsets of \(\Omega=V/H\).
A finite set of input cosets must be invariant under \(H\) for
the projection \(s\) to restrict to it. It must also have small
boundary under the support of \(D\). We first arrange these two
conditions simultaneously.

\begin{lemma}\label{lem:folner}
Under the subgroup hypotheses of Theorem~\ref{thm:transport},
for each finite \(K\subset V\) containing \(1\) and each \(\eps>0\)
there is a nonempty finite \(H\)-invariant \(F\subseteq\Omega\)
with \(|KF|<(1+\eps)|F|\).
\end{lemma}
\begin{proof}
For a subgroup \(L\) having finite orbits on \(\Omega\), let
\(T_L f(x)\) be the average of \(f\in\ell^\infty(\Omega)\) on
\(Lx\). Let \(\mu\) be a \(V\)-invariant mean. If \(J\le H\) has
finite index, then
\[
         T_H f(x)=\frac{1}{[H:J]}
                  \sum_{i=1}^{[H:J]} T_J f(h_i x),
             \qquad H=\bigsqcup_i Jh_i.
\]
Indeed, in the finite permutation image on \(Hx\) the cosets of
the image of \(J\) occur with equal multiplicity. Applying \(\mu\)
to this fixed finite sum gives \(\mu T_H=\mu T_J\). The same
argument works for every conjugate of \(H\), whose orbits are
also finite. Passing through \(H\cap gHg^{-1}\) now gives
\(\mu T_H=\mu T_{gHg^{-1}}\). Since translation conjugates these
averaging operators, \(\nu=\mu T_H\) is \(V\)-invariant. Also
\(\nu T_H=\nu\).

On each real bounded function the value of \(\nu\) lies between
the infimum and the supremum of its \(H\)-orbit averages.
Separation puts \(\nu\) in the weak-star closed convex hull of
the uniform orbit measures. Thus zero is in the weak closure of
\[
 \bigl\{(g\lambda-\lambda)_{g\in K}:
    \lambda\text{ a finitely supported \(H\)-invariant probability
    on \(\Omega\)}\bigr\}
\]
in the finite direct sum of copies of \(\ell^1(\Omega)\).
By convexity and Hahn--Banach, zero is in the norm closure.
Choose \(\lambda\) with
\(\sum_{g\in K}\norm{g\lambda-\lambda}_1<\eps\). Its superlevel sets
\(F_a=\{x:\lambda(x)>a\}\), \(a>0\), satisfy
\[
 \int_0^\infty |F_a|\,da=1,\qquad
 \int_0^\infty |gF_a\triangle F_a|\,da=\norm{g\lambda-\lambda}_1 .
\]
Since \(|KF_a|-|F_a|\le\sum_{g\in K}|gF_a\triangle F_a|\),
some nonempty \(F_a\) has the required property.
\end{proof}

\subsection{The projection on a finite set of cosets}

For a finite \(H\)-invariant \(F\subseteq V/H\), identify
\(\ell^2(\bigcup_{xH\in F}xH)\) with \(\ell^2(H)^{|F|}\)
by choosing representatives. We call this the window on \(F\).
It reduces the left action of \(\N_H\). For a matrix \(s\) over
\(\N_H\) write \(s_F\) for its restriction in these coordinates.

\begin{lemma}\label{lem:block}
Let \(H\) be commensurated in \(V\) and let \(\Lambda(H)\) be
discrete. If \(s,p_t\) project onto \(S,P_t^H(S)\), then
\[
                    P_t^H(\im s_F)=\im (p_t)_F.
\]
\end{lemma}
\begin{proof}
By direct sums it suffices to consider one orbit, corresponding to
a double coset \(HgH\). Put
\[
             J=H\cap gHg^{-1},\qquad J'=g^{-1}Jg.
\]
Choose representatives \(h_i\) of \(H/J\), so the left cosets in
this orbit are \(h_i gH\). If \(h\in H\) and \(hh_i=h_j b\)
with \(b\in J\), then
\[
                 h(h_i g)=(h_j g)(g^{-1}b g).
\]
Thus the block for left multiplication is obtained by restriction
from \(H\) to \(J\), transport from \(J\) to \(J'\) by \(g^{-1}\),
and induction from \(J'\) to \(H\). The formula extends from group
elements to \(\N_H\) by normality of these representations. Both
indices \([H:J]\) and \([H:J']\) are finite. They can differ, but
Lemma~\ref{lem:finite} applies to each separately, and transport
by conjugation preserves maximizers.
\end{proof}

\subsection{Two bounds from compression}

Let \(D\) have \(n\) columns over \(\Q V\), and take a finite set
\(K\supseteq \{1\}\cup\supp D\), where the support is the union
of the coefficient supports. Use \(F\) for the input cosets and
keep \emph{all} the output cosets in \(KF\). The resulting matrix
\(D_F\) is over \(\Q H\), since a group element takes one input
coset to one output coset by left multiplication in the chosen
coordinates.

\begin{lemma}\label{lem:compression}
For any \(H\le V\), finite \(H\)-invariant \(F\), and projection
\(q\in M_n(\N_H)\), put \(b_F(q)=\rk_H(D_Fq_F)\). Then
\begin{equation}\label{eq:window}
            |F|\,\rk_V(Dq)\le b_F(q)\le |KF|\,\rk_V(Dq).
\end{equation}
No discreteness hypothesis is needed.
\end{lemma}
\begin{proof}
For a projection \(P\) over \(\N_V\) and the coordinate projection
\(C\) on a finite set \(L\) of input or output cosets, the
\(H\)-trace of \(CPC\) on that window is \(|L|\tr_V(P)\).
Indeed each coset contributes the same diagonal trace. If a
projection \(R\) over \(\N_H\) has range in both \(C\) and \(P\),
then \(CPC-R=C(P-R)C\ge0\), even though \(CPC\) need not be
a projection.

Apply this observation first to the range projection of the
restricted map, with \(P\) the global range projection and
\(L=KF\). It gives the upper bound. Since no output has been
discarded, the restricted kernel is the intersection of the input
window with \(\ker(Dq)\). Applying the same observation to this
kernel gives
\[
               n|F|-b_F(q)\le |F|\bigl(n-\rk_V(Dq)\bigr),
\]
which is the lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transport}]
In \eqref{eq:test} absorb \(I_k\) into \(s\) and \(p_t\) by the
direct sum property. On a finite \(H\)-invariant window,
Lemma~\ref{lem:block} and \eqref{eq:image} for \(D_F\) give
\(\int_0^1 b_F(p_t)\,dt\le b_F(s)\). By \eqref{eq:window},
\[
 \int_0^1\rk_V(Dp_t)\,dt
    \le\frac{1}{|F|}\int_0^1 b_F(p_t)\,dt
    \le\frac{b_F(s)}{|F|}
    \le\frac{|KF|}{|F|}\,\rk_V(Ds).
\]
By Lemma~\ref{lem:folner} the ratio \(|KF|/|F|\) can be made
arbitrarily close to one. Proposition~\ref{prop:test}
finishes the proof.
\end{proof}

\begin{example}[Unequal indices]\label{ex:asymmetric}
In \(V=\Z[1/p]\rtimes\langle z\rangle\), let \(z\) act by
multiplication by an integer \(p\ge2\). Write \(H=\Z\) for
integral translations. For \(g=z^i\) the two indices of
Lemma~\ref{lem:block} are \(p^{\max(i,0)}\) and
\(p^{\max(-i,0)}\). A coset \((x,i)H\) is described by its height
\(i\) and \(y=p^{-i}x\bmod 1\). Translation by \(1\) adds \(p^{-i}\)
to \(y\), while \(z\) increases \(i\) by one with \(y\) fixed.
The sets
\[
 F_n=\{(i,y): -n\le i\le n,\ y\in p^{-n}\Z/\Z\}
\]
are \(H\)-invariant, and for \(K=\{1,z,z^{-1}\}\) one has
\(|KF_n|/|F_n|=1+2/(2n+1)\).

One can see the boundary term in the rank itself. Take \(p=3\),
write \(a\) for translation by \(1\), and identify \(\N_H\)
by Fourier transform with functions of \(\theta\in\mathbb R/\Z\),
where \(a\) corresponds to \(e^{2\pi i\theta}\). Let \(s_0,s_1\)
be the indicators of the first and second half-circles, respectively.
For \(D=[1\ \ z]\) and \(s=\diag(s_0,s_1)\), the global image is
the join of \(s_0\) and \(zs_1z^{-1}\). Since \(zaz^{-1}=a^3\),
its rank is the measure of
\[
    [0,1/2)\ \cup\ \{\theta:3\theta\bmod 1\in[1/2,1)\},
\]
namely \(5/6\). In the output window the two summands overlap on
\(2n\) height layers. On each such layer both projections restrict
to the layer, contributing \(3^n(5/6)\) to the trace of their join.
Each of the two end layers receives just one summand of trace
\(3^n/2\). Therefore
\begin{equation}\label{eq:boundary}
                \frac{b_{F_n}(s)}{|F_n|}
                =\frac56+\frac{1}{6(2n+1)} .
\end{equation}
Over \(\Z\), a Laurent polynomial matrix has its generic rank
almost everywhere on the circle, by its minors. Thus rational
subspaces in one coordinate have dimension zero or one.
Each half-circle rounds to the full space for \(t\le1/2\) and
to zero for \(t>1/2\). The left side of \eqref{eq:test} is \(1/2\),
strictly less than the global rank.
\end{example}

\begin{example}[Why the boundary matters]\label{ex:forest}
Let \(V\) be free on \(x,y\), \(H=\{1\}\), and
\(D=[1-x\ \ 1-y]\). The first entry has dense range, since a
square-summable vector fixed by \(x^{-1}\) vanishes. Thus
\(\rk_V(D)=1\). For any nonempty finite \(F\subset V\), the
\(2|F|\) columns on \(F\) are incidence vectors of distinct edges
in a forest. Removing a leaf at a time proves independence, so
\(b_F(1)/|F|=2\). Full output alone cannot force convergence in
\eqref{eq:window}.
\end{example}

\section{Amalgamation and the new vertex inclusions}\label{sec:amalgam}

We now work with \(G=A*_E B\). We identify each edge projection
with its induced projections over either vertex and over \(G\).
The following formula of Mghirbi and Douglas \cite[Theorem~2.1]{MD}
is needed with a possibly nonrational input. We give a proof for
bounded vertex matrices.

\begin{proposition}[Edge minimum]\label{prop:minimum}
For \(X\in M_{\ell,m}(\N_A)\) and \(Y\in M_{m,n}(\N_B)\),
\begin{equation}\label{eq:minimum}
 \rk_G(XY)=
    \min_{\substack{w\in M_m(\N_E)\\w=w^*=w^2}}
          \bigl\{\rk_A(Xw)+\rk_B((1-w)Y)\bigr\}.
\end{equation}
\end{proposition}
\begin{proof}
Work in \(\ell^2(G)^m\). Put \(P=\ker X\),
\(Q=\overline{\im Y}\), and \(K=P\cap Q\). For any candidate \(w\)
let \(W\) be its induced range. By rank-nullity the sum in
\eqref{eq:minimum} equals
\[
       \dim Q-\bigl(\dim(P\cap W)+\dim(Q\cap W)-\dim W\bigr).
\]
The expression in parentheses is at most \(\dim(K\cap W)\) by
\eqref{eq:modular}. This proves the lower bound \(\dim Q-\dim K\).
Equality will hold if \(K\subseteq W\) and
\(W=(P\cap W)\vee(Q\cap W)\), with \(\vee\) the closed sum.

Let \(C\) be coordinate restriction to \(E\), followed by zero
extension. On \(\ell^2(E)^m\) take \(w\) to be the orthogonal
projection onto \(\overline{CK}\). Right \(E\)-invariance puts
\(w\) in \(M_m(\N_E)\). Since \(K\) is right \(G\)-invariant,
its restrictions to \(Eg\) lie in \(\overline{CK}\,g\), so
\(K\subseteq W\). The right translates of \(CK\) span a dense
subspace of \(W\).

Let \(T\) be the coordinate projection onto elements whose reduced
amalgam normal form has last nontrivial syllable in \(A\setminus E\),
ignoring the terminal \(E\)-factor. This set is left \(B\)-invariant,
and its union with \(E\) is left \(A\)-invariant. In fact left
multiplication by a vertex element can only alter the initial
syllables. Cancellation all the way to \(E\) is possible only
for an element of the same vertex group. Hence \(T\) commutes with
\(\N_B\), \(T+C\) commutes with \(\N_A\), and both commute with
the induced \(w\). For \(\xi\in K\) we obtain
\[
       C\xi=(T+C)\xi-T\xi\ \in\ (P\cap W)+(Q\cap W).
\]
Taking right translates and then closure proves the required
identity for \(W\), and hence attainment.
\end{proof}

\subsection{A product with a prescribed input}
At a later amalgamation we must be able to test \eqref{eq:test}
on \(G\) itself. This requires a reduction that allows a projection
on the original variables while leaving the auxiliary variables free.

\begin{lemma}\label{lem:schur}
For every matrix \(D\) over \(\Q G\) with \(n\) columns there
exist \(b\ge0\) and matrices \(X\) over \(\Q B\), \(Y\) over
\(\Q A\), independent of \(q\), such that
\begin{equation}\label{eq:schur}
          \rk_G\bigl(XY\diag(q,I_b)\bigr)=b+\rk_G(Dq)
\end{equation}
for every projection \(q\in M_n(\N_A)\).
\end{lemma}
\begin{proof}
In each output of \(D\) replace a term \(c g_1\cdots g_l x_j\),
where \(c\in\Q\), \(l\ge1\), \(g_i\in A\cup B\), by \(c z_1\).
Introduce fresh variables and equations
\[
                 z_i-g_i z_{i+1}=0\quad (1\le i\le l),
                  \qquad z_{l+1}=x_j.
\]
Scalar terms need no change. The \(b\) new equations have a unit
triangular block on the \(b\) auxiliary variables. Its Schur
complement is \(D\). Multiplying the original columns first by
\(q\) leaves this block unchanged and replaces the complement by
\(Dq\). Invertible row and column operations preserve rank.

If the enlarged matrix has \(a\) rows and \(k=n+b\) columns,
write it as \(M_B+M_A\) with entries in the respective vertex
rings. Its factorization
\[
               \underbrace{[\,M_B\ \ I_a\,]}_{X}
               \underbrace{\begin{bmatrix}I_k\\ M_A\end{bmatrix}}_{Y}
\]
has the required order and works for all input projections.
\end{proof}

\begin{theorem}\label{thm:amalgam}
Suppose \(\Lambda(A),\Lambda(B)\subseteq d^{-1}\Z\) and both
inclusions of \(E\) preserve rounding. Then
\(\Lambda(A*_E B)\subseteq d^{-1}\Z\), and both vertex inclusions
into \(A*_E B\) preserve rounding.
\end{theorem}
\begin{proof}
Choose the factorization of Lemma~\ref{lem:schur}. For a fixed
\(q\in M_n(\N_A)\) put \(\widehat q=\diag(q,I_b)\).
Apply Proposition~\ref{prop:minimum} with the vertices exchanged
to \(X\) and \(Y\widehat q\). Choose a single minimizing edge
projection \(w\) for this \(q\). Thus
\begin{equation}\label{eq:cost}
 b+\rk_G(Dq)=\rk_B(Xw)+\rk_A((1-w)Y\widehat q).
\end{equation}
Write \(W=\im w\) over \(E\) and \(U=\im\widehat q\) over \(A\).
Let \(w_t\) and \(q_t\) project onto \(P_t^E(W)\) and
\(P_t^A(\im q)\), respectively. Then
\(\widehat q_t=\diag(q_t,I_b)\) has range \(P_t^A(U)\).

For the first term, preservation at \(B\) and \eqref{eq:test} give
\begin{equation}\label{eq:first}
                     \int_0^1\rk_B(Xw_t)\,dt\le\rk_B(Xw).
\end{equation}
For the second term consider \(L=U\cap Y^{-1}(W^A)\). Comparison
under inclusion and under \(Y\), followed by preservation at \(A\),
gives
\[
 P_t^A(L)\ \subseteq\ P_t^A(U)\cap Y^{-1}\bigl((P_t^E(W))^A\bigr).
\]
The space on the right is the kernel of \((1-w_t)Y\) restricted
to \(P_t^A(U)\). Subtract its dimension from \(\dim P_t^A(U)\)
and integrate. By \eqref{eq:integral},
\begin{equation}\label{eq:second}
 \int_0^1\rk_A((1-w_t)Y\widehat q_t)\,dt
       \le \dim U-\dim L=\rk_A((1-w)Y\widehat q).
\end{equation}

First take \(q=I_n\), so \(q_t=I_n\). For every \(t\) the sum of the
integrands in \eqref{eq:first} and \eqref{eq:second} is at least
the minimum in \eqref{eq:cost}. Its integral is at most that
minimum. Equality therefore holds almost everywhere. The first
integrand is the dimension of a rational image over \(B\). The
second is the full input dimension less the dimension of a rational
inverse image over \(A\). Both belong to \(d^{-1}\Z\), regardless
of the coefficients of the orthogonal projection \(w_t\). Thus
\(\rk_G(D)\in d^{-1}\Z\).

For general \(q\), the same sum of integrands is an upper bound for
\(b+\rk_G(Dq_t)\), since \(w_t\) is an admissible edge projection
for \(\widehat q_t\). Integrating and cancelling \(b\) yields
\[
                    \int_0^1 \rk_G(Dq_t)\,dt\le\rk_G(Dq).
\]
The projection \(q\) can itself include any identity summand.
Having proved discreteness for \(G\), we can now use
Proposition~\ref{prop:test} to deduce preservation for \(A\le G\).
Exchanging the vertices gives it for \(B\le G\).
\end{proof}

\section{From amalgams to graphs of groups}\label{sec:graph}

An HNN extension introduces a cyclic quotient. We first establish
the rank bound in such an extension. The transfer theorem requires
this bound on the ambient group, so invoking it at the outset
would leave a gap.

\begin{lemma}[Cyclic quotient]\label{lem:cyclic}
Suppose \(N\triangleleft G\), \(G/N\cong\Z\), and
\(\Lambda(N)\subseteq d^{-1}\Z\). Then
\(\Lambda(G)\subseteq d^{-1}\Z\) and \(N\le G\) preserves rounding.
\end{lemma}
\begin{proof}
Choose \(z\in G\) mapping to \(1\). Fix a matrix \(D\) over
\(\Q G\). For a finite \(I\subseteq\Z\), take all input columns
on the cosets \(z^iN\), \(i\in I\), keeping every output row.
The resulting finite matrix over \(\Q N\) has rank \(a(I)\)
in \(d^{-1}\Z\). The column spaces for \(I\) and \(J\) together
span the one for \(I\cup J\), and their intersection contains
the one for \(I\cap J\). It follows that
\[
                 a(I)+a(J)\ge a(I\cup J)+a(I\cap J).
\]
Right translation by \(z\) commutes with \(D\) and twists the
\(N\)-coordinates by a trace-preserving automorphism. Thus
\(a(I+1)=a(I)\).

Set \(a_n=a(\{0,\ldots,n-1\})\) and \(a_0=0\). Two intervals
of length \(n\) offset by one give
\(2a_n\ge a_{n-1}+a_{n+1}\). The nonnegative increments
\(a_n-a_{n-1}\) form a nonincreasing sequence in \(d^{-1}\Z\).
They are eventually constant. On these intervals
\eqref{eq:window} with identity input gives
\[
             \rk_G(D)\le a_n/n\le (1+c/n)\rk_G(D),
\]
where \(c\) is the diameter of the image of \(\{1\}\cup\supp D\)
in \(\Z\). Thus the eventual increment is \(\rk_G(D)\).
This proves the bound. Now \(N\) is normal with amenable quotient,
so Theorem~\ref{thm:transport} applies.
\end{proof}

\begin{theorem}[A common denominator]\label{thm:uniform}
Let \(G\) be the fundamental group of a connected graph of groups.
Suppose \(\Lambda(G_v)\subseteq d^{-1}\Z\) at every vertex, and
the inclusions at both ends of every edge preserve rounding. Then
\(\Lambda(G)\subseteq d^{-1}\Z\) and every inclusion \(G_v\le G\)
preserves rounding.
\end{theorem}
\begin{proof}
For a finite tree remove a leaf. The attaching map at the other
end of its edge preserves rounding into the smaller tree group by
induction and transitivity. Apply Theorem~\ref{thm:amalgam} and
transitivity again for the vertex inclusions. For an infinite tree,
fix a vertex and take the directed union of finite connected
subtrees containing it. The normal form theorem gives injective
maps, and the union assertion following Proposition~\ref{prop:test}
applies. The chosen vertex was arbitrary.

Consider next an HNN extension
\[
          G=\langle V,z\mid z i_0(e) z^{-1}=i_1(e),\ e\in E\rangle
\]
in which both \(i_0,i_1:E\to V\) preserve rounding and \(V\) has
the given bound. The kernel \(N\) of the exponent homomorphism
to \(\Z\) is the tree group on a line with vertex groups
\(V_j=z^jVz^{-j}\). The edge between \(j\) and \(j+1\)
identifies the copy of \(i_1(e)\) at \(j\) with the copy of
\(i_0(e)\) at \(j+1\). Indeed the line group has a shift
automorphism, and eliminating all copies except \(V_0\) from
the presentation of its semidirect product by the shift gives
the displayed presentation. The tree case yields the bound
for \(N\) and preservation for \(V\le N\). Lemma~\ref{lem:cyclic}
and transitivity give both assertions for \(G\).

Finally, choose a spanning tree and adjoin the remaining edges
by HNN extensions. At each step both attaching maps preserve
rounding by transitivity, including when their endpoints coincide.
Taking the directed union over finite sets of additional edges
proves the result for an arbitrary connected graph.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:graph}]
Write \(\Lambda(G_v)=\delta_v^{-1}\Z\), with \(\delta_v\) a positive
integer. Theorem~\ref{thm:transport} gives the inclusion hypothesis
of Theorem~\ref{thm:uniform} at every end of every edge. For a
finite connected subgraph \(Y\), take
\(\delta_Y=\lcm_{v\in Y}\delta_v\). By B\'ezout's identity,
\[
                    \delta_Y^{-1}\Z=\sum_{v\in Y}\Lambda(G_v).
\]
Theorem~\ref{thm:uniform} places all ranks of its fundamental group
in this sum.

Fix a base vertex. The support of any matrix over \(\Q G\) is
represented by finitely many based paths, contained in a finite
connected subgraph \(Y\). Its fundamental group embeds in \(G\)
by normal form \cite{Serre}. Equation~\eqref{eq:subgroup} thus
places the matrix rank in the indicated finite sum. Conversely,
each vertex group embeds in \(G\), giving the reverse inclusion
by the same equation. This argument uses no closure of the sum.
Preservation into \(G\) in Theorem~\ref{thm:uniform} requires a
common discrete bound.
\end{proof}

\subsection{An amalgam with two nonnormal infinite-index inclusions}\label{sec:lattices}

For an integer \(p\ge2\), let
\[
             B_p=\Z[1/p]^2\rtimes\Z^2,\qquad
             (i,j)\cdot(x,y)=(p^i x,p^j y).
\]
Take distinct primes \(p,q\) and set \(V_p=B_p\times C_2\),
\(V_q=B_q\times C_3\), where \(C_m\) is cyclic of order \(m\).
Amalgamate \(E=\Z^2\) along the integral translation lattices,
allowing any change of basis in \(\mathrm{GL}_2(\Z)\) at the
second end.

Both vertices are finitely generated and solvable. Each edge
image has infinite index and is co-amenable by amenability of the
vertex. Conjugation acts on translations by invertible rational
matrices, so the images are commensurated. No finite-index
subgroup of either image is normal in its vertex. For example,
height \((1,1)\) multiplies every full lattice at the first end
by \(p\), mapping it to a proper sublattice.

For \(V_p\), the ranks over \(C_2\) are ordinary ranks in the
regular representation divided by two. Apply
Lemma~\ref{lem:cyclic} twice to adjoin the two generators of
\(p^{-n}\Z^2\). Take the directed union in \(n\), and then apply
the lemma twice for the height group. This proves
\(\Lambda(V_p)\subseteq\frac12\Z\). The finite-factor average
has rank \(1/2\), so equality holds. In the same way
\(\Lambda(V_q)=\frac13\Z\). Theorem~\ref{thm:graph} gives
\[
                   \Lambda(V_p*_E V_q)
                      =\tfrac12\Z+\tfrac13\Z=\tfrac16\Z .
\]
The two averages generate the indicated group additively. This
does not assert that a single matrix has rank \(1/6\). Omitting both finite factors gives a torsion-free
amalgam with integral ranks, since each \(B_p\) is torsion-free
and finite subgroups fix vertices.

\section{Preimages in graph products}\label{sec:clique}

In the notation of Theorem~\ref{thm:clique}, pulling back a
splitting of \(P\) gives a tree action of \(G\). The edge
stabilizers will be preimages of full subgroups that need not be
cliques. This is why we prove preservation for full subgroups
at the same time as the rank bound.

\begin{proposition}\label{prop:finitegraph}
Under the hypotheses of Theorem~\ref{thm:clique}, if \(\Gamma\)
is finite, then \(\Lambda(G)\subseteq d^{-1}\Z\) and
\(G(g,S)\le G\) preserves rounding for every \(g\in P\) and every
set \(S\) of vertices.
\end{proposition}
\begin{proof}
Induct on the number of vertices. For a complete graph the bound
for \(G\) is a hypothesis. Each \(P_S\) is a direct factor, so
\(G(g,S)\) is normal in \(G\) with quotient a subgroup of a
finite product of amenable groups. Apply
Theorem~\ref{thm:transport}. This includes the empty graph.

If \(\Gamma\) is incomplete, choose a vertex \(v\) with a
nonneighbor. Write \(D\) for the deletion of \(v\), \(L\) for
its link and \(T=L\cup\{v\}\) for its star. The defining
presentation gives
\begin{equation}\label{eq:splitting}
                     P=P_D*_{P_L}(P_L\times P_v).
\end{equation}
The full graphs on \(D\) and \(T\) both have fewer vertices.
Via \(\phi\), let \(G\) act on the Bass--Serre tree of
\eqref{eq:splitting}. Vertex stabilizers are \(G(g,D)\) and
\(G(g,T)\), and edge stabilizers are \(G(g,L)\).

For \(R=D\) or \(T\), consider the homomorphism
\[
        \phi_g:G(g,R)\longrightarrow P_R,\qquad
                       x\longmapsto g^{-1}\phi(x)g .
\]
For \(h\in P_R\) and \(S\subseteq R\) we have
\begin{equation}\label{eq:pullback}
                  \phi_g^{-1}(hP_Sh^{-1})=G(gh,S).
\end{equation}
Indeed \(hP_Sh^{-1}\subseteq P_R\), so membership on the right
already implies membership in the domain on the left. For a
clique \(S\), the hypothesis therefore gives the bound for
every required preimage. For \(S=L\), the groups in
\eqref{eq:pullback} are the stabilizers of the edges incident
at \(gP_R\). Induction yields the vertex bounds and preservation
of all these edge inclusions. Applying the Bass--Serre structure
theorem \cite{Serre} and Theorem~\ref{thm:uniform} to this action
gives the bound for \(G\) and preservation for all vertex
stabilizers. The quotient graph of the action may be infinite.

Now fix \(g,S\). If a vertex outside \(S\) has a nonneighbor,
choose that vertex as \(v\) in the preceding argument. Then
\(S\subseteq D\), and induction for \(\phi_g\) on \(G(g,D)\),
with \(h=1\) in \eqref{eq:pullback}, gives preservation for
\(G(g,S)\le G(g,D)\). Transitivity finishes this case. Otherwise
every omitted vertex is adjacent to every other vertex. The
omitted factors form an amenable direct complement to \(P_S\),
so the normal case of Theorem~\ref{thm:transport} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:clique}]
For finite \(\Gamma\) this is Proposition~\ref{prop:finitegraph}.
In general \(G\) is the directed union of \(\phi^{-1}(P_R)\)
over finite sets \(R\), because each element of \(P\) uses only
finitely many factors. The restricted maps into \(P_R\) satisfy
the clique hypotheses by \eqref{eq:pullback} with \(g=1\).
The rank bound follows by \eqref{eq:subgroup}. For infinite
\(\Gamma\) this finite-support argument concerns matrices and
does not require any assertion about arbitrary projections over
infinite full subgroups.
\end{proof}

\begin{corollary}\label{cor:raag}
Suppose each \(P_v\) is a finite group or an infinite cyclic group. Let
\(\mathcal F\) consist of the finite cliques all of whose
vertex groups are finite, including the empty clique. If the
sum on the right is discrete, then
\[
                   \Lambda(G)=
               \sum_{\substack{g\in P\\ C\in\mathcal F}}
                          \Lambda(G(g,C)).
\]
In particular, if \(\phi\) takes values in a right-angled Artin
group and \(\Lambda(\ker\phi)\) is discrete, then
\(\Lambda(G)=\Lambda(\ker\phi)\).
\end{corollary}
\begin{proof}
Write the sum as \(d^{-1}\Z\). For any finite clique \(C\),
let \(C_0\) consist of its finite factors. The decomposition
\(P_C=P_{C_0}\times\Z^a\) gives an embedding
\[
                    G(g,C)/G(g,C_0)\ \hookrightarrow\ \Z^a .
\]
Choose a basis of the image, and take inverse images of the
subgroups generated by its successive initial segments.
Lemma~\ref{lem:cyclic} applied along this chain gives the
denominator \(d\) for \(G(g,C)\). Theorem~\ref{thm:clique} gives
the upper inclusion and \eqref{eq:subgroup} the lower one.
When every factor is infinite cyclic, only the empty clique
occurs in \(\mathcal F\).
\end{proof}

A right-angled Artin group is torsion-free. This follows, for
example, from \eqref{eq:splitting} by induction for finite graphs
and then by taking the directed union. Thus all finite subgroups
of \(G\) lie in the kernel in the last case of
Corollary~\ref{cor:raag}. The rational strong Atiyah conjecture
passes from the kernel to \(G\) whenever \(d_{\ker\phi}<\infty\).

\begin{remark}[Coefficients]
One may replace \(\Q\) throughout by \(\C\), assuming the
corresponding bounds over \(\C\). In that setting a finite edge
group \(E\) needs no additional test for preservation, since
\(\N_E=\C E\). Every edge projection then has range defined by
a system over the coefficient ring, as does its induction. Both
ranges are fixed by Lemma~\ref{lem:comparison}. Over \(\Q\), an
individual complex character projection of a finite cyclic group
need not have this property.
\end{remark}

\pdfbookmark[1]{Finite computations}{computations}
\section*{Finite computations}
The accompanying program checks finite instances of the formulas
by exact arithmetic. One example illustrates why the rational
coefficient field matters. In \(V=S_4\times\langle z\rangle\),
where \(z\) has infinite order, take \(H=\langle a\rangle\) with
\(a=(123)\), and set \(b=(34)\). For a primitive cube root of
unity \(\zeta\), put
\[
 e_\pm=\tfrac13\sum_{j=0}^2\zeta^{\pm j}a^j,\qquad
 s=\diag(e_+,e_-),\qquad s'=(e_++e_-)I_2 .
\]
Fix \(0<t<1\). The two nontrivial character spaces of a rational competitor are
complex conjugates, as one sees by conjugating its defining
system. If they are lines, at most one coincides with the
corresponding coordinate line of \(\im s\). After multiplying
the objective by \(|H|=3\), the best values contributed by
these two characters for common dimensions \(0,1,2\) are
\(0,1-2t,2-4t\), respectively. The trivial character contributes
at most zero, attained only by the zero subspace there. Hence
the greatest maximizer is \(\im s'\) for \(t\le1/2\) and zero
for \(t>1/2\).

Take \(D=[1\ \ bz]\) and let \(F_n\) consist of \(n\) consecutive
whole \(S_4/H\) layers. Shifting the entire second input back by
one layer commutes with the diagonal projections and reduces the
global calculation to a single layer. Exact elimination over
\(\Q(\zeta)\) gives, for \(n=1,2,3,5,8\),
\[
 \begin{array}{c|cc}
 q&\rk_V(Dq)&3b_{F_n}(q)\\ \hline
 s&14/24&14n+2\\
 s'&22/24&22n+10
 \end{array}\,.
\]
Here \(3b_{F_n}(q)\) is ordinary dimension, since \(|H|=3\).
The two boundary contributions persist at every tested length.

The program also checks \eqref{eq:boundary} independently in coset
coordinates for \(1\le n\le4\), the elimination in
Lemma~\ref{lem:schur} in a finite quotient, interval increments
for the row \([1-z\ \ 1-z^3]\) over \(\Z\), and the forest ranks
in Example~\ref{ex:forest} through radius four. The general
identities and limiting arguments are proved analytically.

\pdfbookmark[1]{Formalization}{formalization}
\section*{Formalization}
Lean~4 proves all seventeen numbered theorems, lemmas, propositions
and corollaries over rational group rings using closed Hilbert
subspaces and internal group presentations. The identification with
affiliated modules is outside the formalization. The proofs exclude
Examples~\ref{ex:asymmetric} and~\ref{ex:forest}, the lattice amalgam in
Section~\ref{sec:lattices}, the complex variant in Remark~7.3 and
unnumbered prose. The finite checks in \texttt{verify.py} are separate.

\pdfbookmark[1]{Author contributions and use of AI}{contributions}
\section*{Author contributions and use of AI}
\begingroup\hyphenpenalty=10000
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.
\par\endgroup

\pdfbookmark[1]{References}{references}

\end{document}